\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{18334B}\definecolor{teal}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,pdfauthor={Daniel Cahill},pdftitle={Counting perfect covers of abelian two-groups of rank three}}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}
\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\sect}[1]{\section*{\color{ink}#1}}
\begin{document}
\thispagestyle{plain}
\noindent{\small\color{teal}\textbf{Additive combinatorics}\hfill 30 December 2026}\par
\vspace{4pt}\hrule\vspace{13pt}
{\raggedright\LARGE\bfseries\color{ink}Counting perfect covers of abelian two-groups of rank three\par}
\medskip\noindent Daniel Cahill
\begin{abstract}
We prove the recurrence proposed by Greene and Higgins for three cyclic factors. We count covers containing a marked set of involutions by passing to the quotient by its span. The seven lines and seven planes of the two-torsion give the same three multiplicities. We give a self-contained proof of the classical factorization step and a Lean formalization of the recurrence and its initial conditions.
\end{abstract}
\sect{1. The recurrence}
Let $G$ be a finite abelian group of order $2^N$. A perfect cover is an unordered $N$-element subset $S$ of $G$ whose subset sums exhaust $G$, including the empty sum. All sums are unique since there are exactly $2^N$ subsets. Write $C(G)$ for the number of such covers, $D_m=\Z/2^m\Z$, and
\[
 a_{m,n,k}=C(D_m\times D_n\times D_k).
\]
\begin{thm}[{Greene--Higgins, Conjecture 27 \cite[\S5, (15)]{gh}}]
For integers $m\ge n\ge k\ge1$ put $N=m+n+k$. Then
\begin{align*}
a_{m,n,k}={}&2^{N-1}(a_{m-1,n,k}+2a_{m,n-1,k}+4a_{m,n,k-1})\\
 &-3\cdot4^{N-2}(a_{m-1,n-1,k}+2a_{m-1,n,k-1}+4a_{m,n-1,k-1})\\
 &+28\cdot8^{N-3}a_{m-1,n-1,k-1}.
\end{align*}
The count is symmetric in the three exponents and $a_{m,n,0}=C(D_m\times D_n)$.
\end{thm}
An additive isomorphism transports a cover bijectively by transporting each label. Permuting factors and deleting the trivial factor prove both initial conditions. The rank-two counts are those of \cite[Theorem 3]{gh}. We prove the recurrence in Sections 2--3.
\sect{2. Why an involution occurs}
\begin{lem}\label{inv}
Every perfect cover of a nontrivial finite abelian two-group contains an element of order two.
\end{lem}
This is the binary case of the Haj\'os--R\'edei factorization theorem, applied to the direct factors $\{0,a\}$, and explains Conjecture 28 of \cite{gh} for nontrivial groups. We adapt the scaling and replacement arguments of \cite{redei}. The proof below uses only subgroup orders and finite counting.
\newpage
\sect{The scaling argument}
\begin{proof}[Proof of Lemma~\ref{inv}]
Index the original labels as $a_i$, $i\in I$, with $|I|=N$. For an indexed tuple $b$ write $J_b(H)=\{i:b_i\in H\}$. Call $b$ admissible if
\[
 2^{|J_b(H)|}\le |H|\quad\text{for every subgroup }H\le G.
\]
Call $H$ tight if equality holds. The original tuple is admissible by uniqueness of the sums in $H$. For every admissible tuple, $0$ and $G$ are tight and no label vanishes.

Choose an admissible tuple minimizing the sum of the orders of its entries, allowing each $b_i$ to equal $a_i$ or a nonnegative even multiple of it. Doubling a nonzero entry strictly reduces its order. It must therefore violate an inequality. Only one membership can change and all subgroup orders are powers of two. Consequently for every $i$ there is a tight $L$ with
\begin{equation}\label{witness}
 b_i\notin L,\qquad 2b_i\in L.
\end{equation}
Suppress the subscript $b$. For tight $H,L$ we have
\[
 |H+L|\,|H\cap L|=|H|\,|L|=2^{|J(H)\cup J(L)|+|J(H\cap L)|}.
\]
Since $J(H)\cup J(L)\subseteq J(H+L)$, admissibility forces equality of these index sets and tightness of both subgroups on the left.

We claim that the labels in each tight $H$ cover $H$. Induct on $|H|$, starting with $0$. Choose a maximal proper tight subgroup $K$ of $H$, then choose $b_i\in H\setminus K$ by tightness. Take $L$ from \eqref{witness}. If $2b_i\notin K$, the tight subgroup $(K+L)\cap H$ strictly contains $K$ but omits $b_i$ by the union identity. Thus $2b_i\in K$. The subgroup $K\cup(b_i+K)$ has order $2|K|$ and at least one additional label. It is tight, so equals $H$. By induction the labels in $K$ cover $K$, and adjoining $b_i$ covers the second coset. In particular $b$ covers $G$.

To undo the scaling, let $B$ be the sums omitting one label $a$ of a perfect tuple. The sets $B$ and $B+a$ partition $G$, so $B+2a=B$. Replacing $a$ by $(1-2r)a$ for any nonnegative integer $r$ preserves perfection, and such replacements may be made successively.

Write $S=\{i:b_i\ne a_i\}$ and choose $T$ with $\sum_{i\in T}b_i=\sum_{i\in S}a_i$. Replace $a_i$ by $a_i-b_i$ on $S\cap T$ only. These replacements are allowed. The sum of the resulting labels on $S$ now equals their sum on $T\setminus S$. By uniqueness these disjoint sets must both be empty. Thus $a=b$.

Finally take a minimal nonzero tight subgroup $H$ and a label $a_i$ in it. Intersect $H$ with its witness $L$ from \eqref{witness}. The intersection is tight and proper in $H$, hence zero. It contains $2a_i$, proving the lemma.
\end{proof}
\newpage
\sect{3. Counting marked covers}
Let $E=G[2]$ and let $M_d$ count pairs $(S,T)$ with $S$ a perfect cover and $T$ an unordered $d$-element subset of $S\cap E$. A relation among these marked labels over $\F_2$ would give a nonempty zero subsum. Thus they are independent. In rank three, Lemma~\ref{inv} gives $1\le |S\cap E|\le3$. For each of these three possible sizes $r$,
$\binom r1-\binom r2+\binom r3=1$, so
\[
 C(G)=M_1-M_2+M_3.
\]
Fix an independent $T$ with span $H$. Its subset sums are precisely the $2^d$ elements of $H$. Project the remaining $N-d$ labels to $G/H$. Their indexed subset sums cover the quotient and are unique by cardinality. In particular the projected labels are distinct and nonzero. Conversely choose any perfect cover of $G/H$ and one lift of each label. Its lifts together with $T$ cover $G$, by first representing a coset and then its residual element of $H$. Different choices give different sets since each nonzero coset used has just one representative. Thus the number containing $T$ is
\[
 2^{d(N-d)} C(G/H),
\]
the fixed-basis version of the argument in \cite[Lemma 17]{gh}.

Put $(m_1,m_2,m_3)=(m,n,k)$ and $t_i=2^{m_i-1}e_i$ in the cyclic coordinates. These are a basis of $E$. Use the last nonzero coordinate as pivot and eliminate the other pivot coordinates. For a pivot set $I$ each reduced basis vector has form
\[
 t_i+\sum_{j<i,\ j\notin I}c_{ji}t_j,\qquad c_{ji}\in\F_2.
\]
Ordinary elimination gives a unique reduced basis, and all free bits are independent. The quotient reduces each pivot exponent by one. Indeed, first subtract $\sum_{i\in I,\ i>j}c_{ji}2^{m_j-m_i}x_i$ from each nonpivot coordinate $x_j$. These maps are well-defined since $m_j\ge m_i$, and addition reverses the shear. The marked span is now the coordinate pivot span. Reducing each pivot coordinate modulo $2^{m_i-1}$ kills exactly that span. This argument includes equal exponents and $m_i=1$.

\begin{center}\small
\begin{tabular}{@{}clcc@{}}\toprule
$d$ & Pivot sets & Subspaces per set & Unordered bases per space\\\midrule
1 & $1,2,3$ & $1,2,4$ & 1\\
2 & $12,13,23$ & $1,2,4$ & 3\\
3 & $123$ & 1 & 28\\\bottomrule
\end{tabular}
\end{center}
The last column is $\prod_{j=0}^{d-1}(2^d-2^j)/d!$, by choosing successive independent vectors and forgetting order. Substitution in the alternating sum gives Theorem~1.\hfill$\square$
\newpage
\sect{4. Formal statement and sources}
The attached project uses Lean 4.37.1 and Mathlib revision \texttt{58f6e1abecd1}. The theorem \texttt{GH.conjecture27} quantifies over three natural exponents with hypotheses $n\le m$, $k\le n$, $1\le k$. Counts are cardinalities cast to integers before the subtraction. The declarations \texttt{GH.symmetry} and \texttt{GH.boundary} hold for all natural exponents. The boundary identifies the actual rank-two count, so the recurrence requires no assumed counting oracle. The separate polynomial formulas of \cite{gh} are outside this theorem.

\medskip
\noindent\textbf{Proof correspondence.} The indexed proof of Lemma~\ref{inv} passes to the subtype of labels in the unordered set. The lift calculation uses an arbitrary surjective additive map whose kernel consists exactly of the subset sums of the marked set, with the specified cardinality ratio. The three cyclic coordinates supply such maps explicitly. Lean checks the finite list of subspaces and their basis multiplicities by kernel reduction on $(\Z/2\Z)^3$. All exponents remain variables throughout the quotient and counting arguments.

\medskip
\noindent\textbf{Related formal work.} The ATLAS library \cite{atlas} formalizes relevant results of Greene and Higgins, including a subgroup lifting count and rank-two and elementary-by-cyclic enumeration. Its order-two argument for two cyclic factors uses a bound of three nonzero involutions. The proof here uses the general factorization argument and derives the rank-three coefficients directly.

\vfill
\noindent\small\textbf{Contributions.} Daniel Cahill directed the research. OpenAI's ChatGPT and Codex developed the mathematical argument, drafted the paper and produced the Lean formalization. The software checks concern the stated formal results. No claim of external peer review or priority is made.
\par\medskip\noindent\textbf{AI tools.} OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used in research, proof development, formalization, verification and manuscript writing. The accompanying Lean verification covers the precise formal statements documented in the proof project; independent human peer review is not claimed.
\end{document}